\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123E46}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
 pdftitle={Comparing linear extension counts at height two},
 pdfauthor={William Bergamo},
 pdfsubject={The coincidence problem and the order of two maximal elements},
 pdfkeywords={posets, linear extensions, counting complexity, exact comparison}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\field}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\ce}{\mathsf{C}_{=}\mathsf P}
\newcommand{\pp}{\mathsf{PP}}
\newcommand{\gp}{\mathsf{GapP}}
\newcommand{\shp}{\#\mathsf P}
\newcommand{\bit}{\{0,1\}}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 003 \quad / \quad RESEARCH DRAFT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink} Comparing linear extension counts\\[3pt] at height two\par}
  \vspace{3mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 15 December 2026\par}
\end{center}
\begin{abstract}
We give a deterministic polynomial-time many-one reduction from
testing whether a counting gap is zero to equality of the numbers
of linear extensions of two posets. They have height two and differ
only in the placement of one leaf. This proves the completeness
conjecture of Chan and Pak for the coincidence problem. A second
version asks whether two maximal elements are equally likely to come
first relative to each other. In both problems equality is
$\ce$-complete and strict comparison is $\pp$-complete.
The construction preserves the sign of the gap by summing over
orientations of pairs in an order polytope.
\end{abstract}

\section{One change to a precedence constraint}
A linear extension of a finite partially ordered set $Q$ is a listing
of its elements respecting every required precedence. Write $e(Q)$
for the number of such listings. Suppose a new task must precede
just one of two terminal tasks. Can we tell whether the choice
changes the number of valid schedules?

\begin{theorem}\label{main}
Let $Q$ be a connected height-two poset with distinct maximal elements
$p_0,p_1$. Let $Q_j$ add a single element below $p_j$ and incomparable
with all other elements of $Q$. Each of the tests
\[
 e(Q_1)=e(Q_0),\qquad
 \Pr_Q[p_0\text{ precedes }p_1]=1/2
\]
is $\ce$-complete under polynomial-time many-one reductions. Replacing
equality by $>$ in either test gives a $\pp$-complete problem.
The probability is uniform over linear extensions of $Q$.
Hardness holds even when all three cover graphs have maximum
degree at most $82$ and lower-level degrees at most four.
\end{theorem}

Height counts elements in a largest chain. Connectedness and degrees
refer to the undirected graph of cover relations. We also prove completeness when the input consists of two strict
order matrices of the same size. Hardness already holds for the
pairs $Q_1,Q_0$ above.
Chan and Pak conjectured completeness for general posets under
Turing reductions \cite[\S12.4]{survey}.

\medskip
\noindent\field{Methodology and AI assistance}
William Bergamo directed the investigation, designed and refined
the prompts, redirected stalled work and requested a broader
literature review. OpenAI Astra (\texttt{gpt-6.3-astra} in Codex) developed the reduction and proof,
searched the literature, drafted the paper and wrote the tests
and Lean proofs. The paper has not been peer reviewed. Section~\ref{checks} describes the checks.

\newpage
\linespread{1.15}\selectfont
\section{Encoding a signed count}\label{encoding}

\noindent\field{Proof outline}
Assign a value to each task and sort by value. The order of
the two values in a pair will encode one bit. A sequence of
overlapping triples of pairs lets a single comparison at its
end detect the parity of selected bits. We use this parity
to cancel assignments that violate any clause, and to give
the remaining assignments their prescribed signs.

\medskip
\noindent\field{The starting problem}

A $\shp$ function counts fixed-length binary witnesses accepted by
a polynomial-time test. The length is polynomial in the input size.
We use the gap characterizations \cite{gaps}. Differences of two
such counts form $\gp$. Their zero tests define $\ce$, and their
strict positivity tests define $\pp$.

Given $g\in\gp$ and input $x$, take a circuit with a distinguished
bit $s$ that selects between the two verifiers for $g$, with $x$
hardwired. Use a common witness register, requiring unused bits
to be zero. Thus $g(x)$ is the sum of $(-1)^s$ over accepting inputs.
The verifier circuits can be produced in polynomial time by
unrolling the two polynomial-time computations.

Our aim is to represent each accepting input by an equal positive
weight, with only $s$ affecting its sign. To achieve equal weights
we first convert the predicate to a collection of lists of literals.
Each list must contain exactly one true literal.

\medskip
\noindent\field{Gate constraints}
Take binary AND and unary NOT, allowing constants and reuse.
For $z=\neg a$ use $(a,z)$. Pin constants and the accepting
output by one-entry lists. For $z=a\wedge b$ take fresh bits
$y_{ij}$ for $i,j\in\bit$ and require
\[
\begin{gathered}
 (y_{00},y_{01},y_{10},y_{11}),\qquad (\neg z,y_{11}),\\
 (\neg a,y_{10},y_{11}),\qquad (\neg b,y_{01},y_{11}).
\end{gathered}
\]
The only allowed indicator equal to one is $y_{ab}$, so the correct
gate values extend uniquely. Include $(v,\neg v)$ for any unused
input bit, including $s$ if needed.

Split a four-entry list $(a,b,c,d)$ into $(a,b,w)$ and $(\neg w,c,d)$
with fresh $w$. Exactly one true entry in the original list is
necessary and sufficient, and then $w$ is forced. Replace every
variable by a separate copy at each occurrence, preserving signs.
For consecutive copies $u,v$ add the list $(u,\neg v)$ enforcing
equality. Read $s$ at one designated copy. Every variable now
occurs at most three times, each list has length at most three,
and the signed count is unchanged.

\medskip
\noindent\field{Ordinary clauses}
For each list of length $h$ use the disjunction of its entries
and one binary clause forbidding each pair from being true together.
A satisfying list has one true literal in its main clause.
Of the binary clauses, $h-1$ have one true literal and
$\binom{h-1}{2}$ have two. This distribution depends only on
$h$. An invalid list has an unsatisfied clause. Section~\ref{clauses}
uses this property to make every valid choice contribute equally.

\newpage
\section{From orders to products of minima}\label{path}

Give the elements of a poset independent uniform values in $(0,1)$.
A listing obtained by sorting the values is uniform, with ties
of probability zero. The probability of respecting the order of an
$N$-element poset is $e(Q)/N!$, the familiar volume interpretation
of the order polytope \cite{stanley}.

For two levels, fix the values of the upper elements. A lower
element that must precede upper elements with values $a,b,c$
contributes $\min(a,b,c)$ to the conditional probability.
All such factors multiply by independence. We specify lower
elements by their factors, using the same name for an upper
element and its value. A repeated factor always uses a fresh
lower element. A singleton factor $a$ means one leaf below $a$.

\medskip
\noindent\field{Two ways to take a difference}
The common order $Q$ will have $N$ elements. Its two distinguished
maxima are $p_0,p_1$. Integrate the product of lower factors over
the upper values, inserting one of the following terminal factors.
\[
\begin{array}{cl}
 p_1-p_0 & \text{gives }\big(e(Q_1)-e(Q_0)\big)/(N+1)!,\\[3pt]
 \operatorname{sgn}(p_1-p_0)&
 \text{gives }\big(e_{01}(Q)-e_{10}(Q)\big)/N!.
\end{array}
\]
Here $e_{ij}$ counts extensions placing $p_i$ before $p_j$.
Our goal is for each integral to equal $g(x)$ times a strictly
positive number. The second sign then also compares the
probability in Theorem~\ref{main} with $1/2$.

\medskip
\noindent\field{Pairs and orientations}
Group some upper elements into named pairs $A=(A_0,A_1)$.
Write the sorted values as $a^-<a^+$ and define the orientation
bit to be the index of the smaller entry. For integration we
can first fix the sorted values and sum over both orientations.
This splits the original square into two triangles, so no
normalization is needed.

For three named pairs $A,B,C$, a cap $z$ and $d\in\bit$, put
\[
 H_{d,z}(A,B,C)=
 \prod_{\substack{i,j,k\in\bit\\ i+j+k\equiv d\pmod 2}}
          \min(A_i,B_j,C_k,z).
\]
The cap is a single upper element or the number 1, in which
case it is omitted from the neighbor sets. Each product costs
four lower elements. Reversing any one pair interchanges the
two parities.

\medskip
\noindent\field{Example}
In $H_{1,1}$ the four triples of subscripts are $001,010,100,111$.
If each sorted pair takes the values $(1/4,3/4)$, the four
minima are $1/4,1/4,1/4,3/4$. Reversing any one pair replaces
the last multiset by four copies of $1/4$. Reversing two
restores the original product. We next use this symmetry to
carry a sign along a sequence of pairs.

\newpage
\section{A path that transmits a sign}\label{links}

In each of the products below the three arguments of $H$ are
the same. Use three types of links,
\[
 L_r=H_{1,r},\qquad R_q=H_{1,1}H_{0,q},\qquad D=H_{1,1}.
\]
For a link $F$ let $\delta F$ be its value when all three
orientations are zero minus its value when one is reversed.
Write $v$ for the largest of the three smaller entries and $w$
for the smallest of the three larger entries.

\begin{lemma}\label{linksign}
All three differences are nonnegative. They are positive exactly
under the following conditions, respectively,
\[
 v<\min(w,r),\qquad \max(v,q)<w,\qquad v<w .
\]
\end{lemma}
\begin{proof}
Consider sorted pairs and omit the cap. For a threshold $u$,
the number of minima at least $u$ in the odd product minus
the number in the even product equals
\[
 \prod_{a\in\{A,B,C\}}
   \big(\mathbf 1_{\{a_1\ge u\}}-\mathbf 1_{\{a_0\ge u\}}\big)
       =\mathbf 1_{\{v<u\le w\}}.
\]
This follows by expanding the product. If $v\ge w$ the multisets
of minima coincide. Otherwise the odd multiset replaces one copy
of $v$ by $w$. Capping preserves the other three common factors.
For $v<w$ the odd-to-even ratio at cap $z$ is therefore
$\min(w,z)/\min(v,z)$. For $R_q$ divide the uncapped ratio by
the ratio at $q$. All three conditions follow.
\end{proof}

\noindent\field{The path sum}
Use pairs $U_0,\ldots,U_m$. Add the initial factor $U_{0,1}$.
Link $j$ uses $U_{j-1},U_j$ and a third pair with orientation
$\alpha_j$, which can recur. Set $(p_0,p_1)=U_m$. Write $d_i>0$
for the difference between the sorted values of $U_i$.
Summing the initial factor, all links and the terminal factor
as a product over all path orientations gives
\begin{equation}\label{pathsum}
 d_0\,B\,(-1)^{\sum_j \alpha_j}\prod_{j=1}^m\delta F_j,
 \qquad B=d_m\ \text{or}\ 1,
\end{equation}
in the two respective comparisons. Indeed, writing the path bits
as $b_i$, use independent summation coordinates $b_0$ and
$b_{j-1}\oplus b_j$. Their parity is $b_m$, which supplies
the terminal sign. The alternating sum over $b_0$ gives $d_0$.
Each other coordinate contributes the equal-bit link value
minus the unequal-bit value, namely $(-1)^{\alpha_j}\delta F_j$.

\medskip
\noindent\field{Choosing the sign}
A third pair used twice contributes no sign. Using it three
times gives its orientation a sign. This lets two links
enforce the inequalities $a^-<r$ and $a^+>q$ for a third
pair $A$. An optional third link then includes its orientation
in the parity. The path pairs are fresh and appear nowhere
else except in their incident links and endpoint factors.

\newpage
\section{Enforcing the clauses}\label{clauses}

Use an upper pair $T$ for each Boolean variable. Its orientation
is the truth value. A positive occurrence reads $\tau=T_1$,
a negative occurrence reads $\tau=T_0$. Thus $\tau$ is the
smaller entry exactly when the literal is true. Let $\bar\tau$
denote the other entry.

Each exact-one list gets two private upper vertices $r,q$.
Each ordinary clause derived from it gets a private auxiliary
pair $A$. Build one path as in Section~\ref{links}. The table
gives consecutive links to append for each indicated item,
using one designated third pair per item.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Item & Third pair & Links\\
\midrule
Each entry of the list & Variable $T$ & $L_r,\ R_q$\\
Each derived clause, including the main one & Auxiliary $A$ & $L_r,\ R_q,\ D$\\
Once at the end of the entire path & Sign variable & $D$\\
\bottomrule
\end{tabular}
\end{center}
The sign in \eqref{pathsum} is now $(-1)^s$ times one minus
sign for each reversed auxiliary. A nonzero product of link
differences forces every variable and auxiliary pair at a list
to have smaller value below $r$ and larger value above $q$.

\medskip
\noindent\field{Six lower vertices per literal}
Write $\ell=\min(r,q)$. For each literal in each ordinary clause
add lower vertices for these six factors,
\begin{equation}\label{six}
\begin{array}{lll}
 \min(A_1,q), & \min(A_1,\tau,\ell), & \min(A_0,\ell),\\
 \min(A_0,\tau,q), & \min(A_0,\bar\tau,\ell), &
 \min(A_1,\bar\tau,\ell).
\end{array}
\end{equation}
Every occurrence of $\ell$ expands to the two neighbors $r,q$.
If $r\ge q$, the six factors as a multiset are invariant under
swapping the auxiliary entries. The alternating sum over that
auxiliary vanishes.

Otherwise assume $r<q$ and the link differences are nonzero.
Let $a^-<a^+$ be the auxiliary values. Put
\[
 C=a^-\prod_{t\in\{\tau,\bar\tau\}}\min(a^-,t)\min(r,t).
\]
This quantity is independent of both orientations.
Substituting $a^-<r<q<a^+$ and the analogous inequalities for
$T$ gives the following products of the six factors.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Literal & $A_0=a^-$ & $A_0=a^+$\\
\midrule
True  & $Cq$ & $Cr$\\
False & $Cq$ & $Cq$\\
\bottomrule
\end{tabular}
\end{center}
In particular the table allows either ordering of the two small
values. Their minimum occurs in $C$.

\newpage
\section{Proof of the reduction}\label{assemble}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix the singleton and sorted pair values. We may assume all
link differences are positive and $r<q$ in every list, since
otherwise the contribution after summation is zero.
An ordinary clause of length $b$ with $d$ true literals has
one auxiliary shared by all its literals. Summing its two
orientations with opposite signs in the table gives
\begin{equation}\label{clausevalue}
   \left(\prod_{\text{literals}} C\right)
       q^{b-d}(q^d-r^d).
\end{equation}
This expression vanishes exactly for $d=0$.

For a satisfying assignment every list contributes the same
product regardless of which entry is true. Indeed, each $C$
is fixed and the multiset of pairs $(b,d)$ is fixed by
Section~\ref{encoding}. The use of common $r,q$ for all clauses
of one list is essential. For example, a valid three-entry list
has the four pairs $(3,1),(2,1),(2,1),(2,2)$.
A violated list kills the entire product.

It follows from \eqref{pathsum} and \eqref{clausevalue} that
summing over the variable orientations leaves a nonnegative
common weight times the signed number $g(x)$. The common weight
is defined from the prescribed valid patterns even when there
is no satisfying assignment. It has positive integral in both
comparisons. Take all smaller entries in $(0,1/4)$, all $r$ in
$(1/4,1/2)$, all $q$ in $(1/2,3/4)$ and all larger entries in
$(3/4,1)$. This open region makes every link difference and
every prescribed valid clause factor positive.

In particular, there are constants $\lambda,\mu>0$, allowed to
depend on the instance, for which
\[
 e(Q_1)-e(Q_0)=\lambda g(x),\qquad e_{01}(Q)-e_{10}(Q)=\mu g(x).
\]
Both signs agree with that of $g(x)$, including zero. The reduction only writes down the
cover relations. It never evaluates the integrals.

\medskip
\noindent\field{Size and degrees}
Each link connects all its upper vertices through its lower
vertices, since each two of the three pairs occur together in
all four combinations of entries. The path thus connects the
whole graph. All relations go from lower to upper. Each lower
element has at most four neighbors. A path entry has at most
eight, allowing for the endpoint leaves. An auxiliary entry
has at most $2+4+2+3\cdot3=17$. A variable entry has at most
$3(2+4+3\cdot2)+2=38$. Indeed each original occurrence is in
at most three ordinary clauses, each using that entry twice.
At most seven pairs receive capped links per list and there
are at most nine ordinary literal occurrences. Either singleton
has degree at most $4\cdot7+6\cdot9=82$.

The construction uses linearly many vertices and edges in
the normalized input length. Finally, all counts compared are
in $\shp$ by testing canonical encodings of permutations.
Thus the two differences are in $\gp$. Starting with any zero
test or strict positivity test of a gap we have produced one
instance with the same answer, as required.
\end{proof}

\newpage
\section{An example and reproducible checks}\label{checks}

\noindent\field{The smallest pin}
Take the sign bit alone, with the single list $(\neg s)$.
There is just one accepting input and $g=1$. The upper vertices
are the pair $T$ for $s$, a clause pair $A$, two singleton
cutoffs $r,q$, and seven pairs $U_0,\ldots,U_6$. The six
links in order are as follows.
\begin{center}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Link number & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
Third pair & $T$ & $T$ & $A$ & $A$ & $A$ & $T$\\
Type & $L_r$ & $R_q$ & $L_r$ & $R_q$ & $D$ & $D$\\
Lower elements & 4 & 8 & 4 & 8 & 4 & 4\\
\bottomrule
\end{tabular}
\end{center}
The common order has $20$ upper elements and $32+1+6=39$
lower elements, including the initial leaf and the literal
factors. Each of the two orders compared has $60$ elements.
Exact counting gives $e(Q_1)>e(Q_0)$ and $e_{01}>e_{10}$.
Replacing the pin by $(s)$ reverses both inequalities.
The integer differences are in \texttt{code/expected.txt}.

\medskip
\noindent\field{Counting without the sign calculation}
For a subset $S$ of the upper level, retain just $S$ and its
lower neighbors. Let $n(S)$ be their total number of vertices
and $f(S)$ the extension count. Set $f(\varnothing)=1$. For nonempty $S$,
\[
 f(S)=\sum_{v\in S} f(S\setminus\{v\})
             \frac{(n(S)-1)!}{n(S\setminus\{v\})!}.
\]
The last element must be an upper vertex $v$. Removing it
leaves the smaller instance and some isolated lower vertices.
The factorial ratio counts ways to insert these distinct vertices
before the last position. To require $p_0$ before $p_1$, assign
zero to every $S$ containing $p_1$ without $p_0$. Apply the
recurrence only to the other nonempty sets. This excludes exactly
the forbidden upper orders.

\medskip
\noindent\field{Scope of the checks}
The Lean proof in
\texttt{Completeness.lean} establishes Theorem~\ref{main} and the two-matrix
version. It uses fixed binary machines with polynomial clocks and
polynomial witness lengths. It proves membership on all strings,
including malformed inputs, and constructs polynomial-time writers
for the reductions. The formal proof uses finite grids to compare
counts. It also proves the subset recurrence separately.

The Python program compares the recurrence with direct enumeration
on 49 small graphs, checks the gadgets and computes both pin examples.
The exponential enumeration serves only to check examples.

\newpage
\linespread{1.08}\selectfont
\section{Comparison with earlier work}

\noindent\field{Exact evaluation}
Brightwell and Winkler \cite{bw} established the hardness of
counting linear extensions and computing relative-order
probabilities. Dittmer and Pak \cite[Theorem 1.1]{dp} proved
$\shp$-completeness of counting at height two. Their reduction
combines residues from multiple counts. Arenas, Schild and
Subercaseaux \cite[\S4]{ass} give a different reduction using
interpolation. Neither recovery procedure by itself maps equality
of two arbitrary witness counts to equality of two extension counts.
In particular, recovering a number from several oracle answers
does not say how to preserve the sign of a difference in one instance.

\medskip
\noindent\field{Coincidence}
Chan and Pak \cite[Theorem 1.4 and Example 5.15]{coincidence}
established a polynomial-hierarchy consequence for the coincidence
problem, including posets of dimension two.
Dimension two means an intersection of two linear orders.
Height two means that every chain has at most two elements.
Their paper points out the separate difficulty for height two.
Their survey \cite[\S12.4]{survey} conjectures $\ce$-completeness
for general posets under Turing reductions.
Theorem~\ref{main} gives a single many-one reduction at height
two. It leaves the dimension of the output unrestricted.

\medskip
\noindent\field{Limits}
No bound separating a nonzero probability gap from zero by an
inverse polynomial is claimed. The reduction concerns exact
comparison. It does not show that every sufficiently large integer
occurs as an extension count at height two.
The literature search through 16 December 2026 found no earlier proof
of the comparison result. Priority remains subject to correction.
The accompanying prior-work notes give the search scope and links.

\end{document}